\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\title{Propositional Resolution, DPLL Simplification Rules, and Horn-SAT Completeness in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{ResolutionHorn.lean}, namespace \texttt{ResolutionHorn}) of propositional resolution, the Davis--Putnam--Logemann--Loveland (DPLL) simplification rules, and Horn-SAT completeness. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) literals, clauses, CNF formulas, and Boolean/propositional satisfaction semantics; (ii) tautology detection and elimination (proving both soundness and completeness: a clause is valid if and only if it contains a complementary literal pair) together with subsumption elimination preserving logical equivalence and pairwise non-subsumption; (iii) soundness and refutation completeness of propositional resolution via Davis--Putnam variable elimination, yielding the exact equivalence $\mathrm{Unsatisfiable}(F) \iff F \vdash_{\mathrm{res}} \square$; (iv) CNF conditioning, exact logical equivalence preservation of unit propagation (keeping the unit clause), single-step unit resolution, semantic splitting, pure-literal elimination (coinciding with conditioning, preserving equisatisfiability, strictly shrinking clause count, and accompanied by a counterexample showing it does not preserve logical equivalence in general), well-founded iterated unit propagation with the explicit termination bound $\mathrm{varCount}(G) + |\mathrm{trail}| \le \mathrm{varCount}(F)$, and a complete verified DPLL decision procedure; and (v) Horn clauses and formulas (closure under conditioning, unit propagation, and resolution), completeness of unit propagation for Horn-SAT, explicit construction and uniqueness of the pointwise minimum model via \texttt{posTrailAssign}, closure of Horn models under pointwise conjunction, exact characterization of entailed positive literals, correctness of the Horn-SAT decision procedure, and a counterexample showing incompleteness of unit propagation on non-Horn formulas. All 41 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext} alone for 1 declaration, \texttt{propext, Quot.sound} for 17, and \texttt{propext, Classical.choice, Quot.sound} for 23).
\end{abstract}


\section{Introduction}
Propositional resolution \cite{robinson1965} and the Davis--Putnam--Logemann--Loveland (DPLL) family of simplification rules \cite{davis1960,davis1962} form the theoretical backbone of modern conflict-driven clause-learning (CDCL) SAT solvers \cite{biere2009}. A central tractable fragment is propositional Horn-SAT, where every clause contains at most one positive literal and iterated unit propagation alone is both sound and complete, producing the unique pointwise minimum model \cite{dowling1984}.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{ResolutionHorn.lean}, namespace \texttt{ResolutionHorn}, 1{,}847 lines, 70{,}761 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 41 declarations are archived in \texttt{anc/verification.log}.

\section{Syntax, Semantics, and Simplification Rules}

We index propositional variables by $\mathrm{Var} := \mathbb{N}$ and define literals as pairs \texttt{Lit} consisting of a variable \texttt{var} and a Boolean polarity \texttt{pos}, with constructors \texttt{mkPos}, \texttt{mkNeg}, and involutive complementation \texttt{Lit.neg} (\texttt{neg\_neg}, \texttt{neg\_ne\_self}). Clauses are lists of literals (\texttt{Clause := List Lit}) and CNF formulas are lists of clauses (\texttt{CNF := List Clause}). A truth assignment $a : \mathrm{Var} \to \mathrm{Bool}$ evaluates a literal via \texttt{evalLit} (satisfying \texttt{evalLit\_neg}: $\mathrm{evalLit}\,a\,(\bar{l}) = \neg\,\mathrm{evalLit}\,a\,l$), satisfies a clause iff some literal evaluates to \texttt{true} (\texttt{satClause}), and satisfies a CNF formula iff every clause is satisfied (\texttt{satCNF}). We define matching computable evaluators \texttt{satClauseB} and \texttt{satCNFB}, together with \texttt{Satisfiable}, \texttt{Unsatisfiable}, \texttt{EquivCNF}, \texttt{Equisat}, \texttt{ValidClause}, and \texttt{entails}.

We also include a small core helper section defining constructive list deduplication \texttt{dedup} (\texttt{mem\_dedup\_iff}, \texttt{nodup\_dedup}) and the cardinality bound \texttt{length\_le\_of\_subset\_nodup}, which powers our termination measure.

\subsection{Tautology Elimination}

A clause $C$ is flagged as tautological (\texttt{isTaut C = true}) iff it contains some literal $l$ together with its complement $\bar{l}$ (\texttt{isTaut\_eq\_true\_iff}).

\begin{theorem}[Characterization of Tautologies]
For every clause $C$, $\texttt{isTaut}(C) = \mathrm{true} \iff \mathrm{ValidClause}(C)$ (\texttt{isTaut\_iff\_valid}). Consequently, removing all tautological clauses (\texttt{elimTaut}) preserves logical equivalence: $\mathrm{EquivCNF}(\mathrm{elimTaut}(F), F)$ (\texttt{elimTaut\_equiv}).
\end{theorem}
\begin{proof}
Soundness (\texttt{isTaut\_valid}) holds because any assignment satisfies either $l$ or $\bar{l}$. For completeness, if $\texttt{isTaut}(C) = \mathrm{false}$, define $a(v) := \neg\mathbf{1}[\mathrm{mkPos}(v) \in C]$. Every positive literal $l = \mathrm{mkPos}(v) \in C$ evaluates to \texttt{false}; every negative literal $l = \mathrm{mkNeg}(v) \in C$ cannot coexist with $\mathrm{mkPos}(v) \in C$, so $a(v) = \mathrm{true}$ and $l$ again evaluates to \texttt{false}. Thus $C$ is falsified by $a$.
\end{proof}

\subsection{Subsumption Elimination}

Clause $C$ \emph{subsumes} clause $D$ (\texttt{Subsumes C D}) if every literal of $C$ occurs in $D$, with Boolean decision test \texttt{subsumesB} (\texttt{subsumesB\_eq\_true\_iff}). The accumulator-based procedure \texttt{elimSubsumed} scans clauses left to right, discarding any clause subsumed by an already-retained clause or a later clause.

\begin{theorem}[Subsumption Elimination]
For every CNF formula $F$:
\begin{enumerate}
\item Every clause of $\mathrm{elimSubsumed}(F)$ lies in $F$ (\texttt{elimSubsumed\_subset}), and every clause of $F$ is subsumed by some clause of $\mathrm{elimSubsumed}(F)$ (\texttt{elimSubsumed\_subsumes}).
\item $\mathrm{EquivCNF}(\mathrm{elimSubsumed}(F), F)$ (\texttt{elimSubsumed\_equiv}) and $|\mathrm{elimSubsumed}(F)| \le |F|$ (\texttt{elimSubsumed\_length\_le}).
\item No two distinct list positions in $\mathrm{elimSubsumed}(F)$ subsume each other (\texttt{elimSubsumed\_pairwise\_nonSubsuming}).
\end{enumerate}
\end{theorem}
\begin{proof}
The loop maintains the invariant that every clause in the original prefix/suffix is subsumed by some element of $\mathrm{acc} \mathbin{+\!+} \mathrm{rest}$; when a clause $x$ is dropped because some $c' \in \mathrm{acc} \mathbin{+\!+} \mathrm{xs}$ subsumes $x$, transitivity of \texttt{Subsumes} preserves the invariant. Pairwise non-subsumption follows by also tracking that no element of \texttt{rest} subsumes any element of \texttt{acc}.
\end{proof}

\section{Propositional Resolution: Soundness and Completeness}

Write $\mathrm{removeLit}(C, l)$ for $C$ with all occurrences of $l$ removed, and define the binary resolvent on pivot $l$ as
\[
\mathrm{resolvent}(C_1, C_2, l) := \mathrm{removeLit}(C_1, l) \mathbin{+\!+} \mathrm{removeLit}(C_2, \bar{l}).
\]
Derivability \texttt{ResDerives F C} ($F \vdash_{\mathrm{res}} C$) is defined inductively from axioms $C \in F$ (\texttt{ax}) and the binary resolution rule (\texttt{res}): if $l \in C_1$, $\bar{l} \in C_2$, $F \vdash_{\mathrm{res}} C_1$, and $F \vdash_{\mathrm{res}} C_2$, then $F \vdash_{\mathrm{res}} \mathrm{resolvent}(C_1, C_2, l)$. No weakening rule is required.

Soundness of a single step (\texttt{resolution\_sound}) holds by case-splitting on $\mathrm{evalLit}\,a\,l$: if \texttt{false}, the witness satisfying $C_1$ differs from $l$; if \texttt{true}, $\mathrm{evalLit}\,a\,\bar{l} = \mathrm{false}$, so the witness satisfying $C_2$ differs from $\bar{l}$. Induction on \texttt{ResDerives} gives \texttt{resDerives\_sound} ($F \vdash_{\mathrm{res}} C \implies F \models C$) and \texttt{resRefutation\_unsat} ($F \vdash_{\mathrm{res}} \square \implies \mathrm{Unsatisfiable}(F)$).

For completeness, we formalize the Davis--Putnam variable elimination step \texttt{dpStep F v}: partition $F$ into clauses free of $v$ (\texttt{rest}), clauses containing $+v$ but not $-v$ (\texttt{posOnly}), and clauses containing $-v$ but not $+v$ (\texttt{negOnly}) (discarding clauses containing both $+v$ and $-v$), and form \texttt{rest} appended with all resolvents $\mathrm{resolvent}(C_1, C_2, +v)$ for $C_1 \in \texttt{posOnly}$ and $C_2 \in \texttt{negOnly}$.

\begin{lemma}[Davis--Putnam Elimination]
For every CNF formula $F$ and variable $v$:
\begin{enumerate}
\item No clause in $\mathrm{dpStep}(F, v)$ mentions $v$ (\texttt{dpStep\_no\_var}), and every clause in $\mathrm{dpStep}(F, v)$ is resolution-derivable from $F$ (\texttt{dpStep\_derivable}).
\item $\mathrm{Equisat}(\mathrm{dpStep}(F, v), F)$ (\texttt{dpStep\_equisat}).
\end{enumerate}
\end{lemma}
\begin{proof}
If $a \models F$, soundness gives $a \models \mathrm{dpStep}(F, v)$. Conversely, suppose $a \models \mathrm{dpStep}(F, v)$, and assume for contradiction that neither $a[v \mapsto \mathrm{true}]$ nor $a[v \mapsto \mathrm{false}]$ satisfies $F$. Then some $C_2 \in F$ is falsified by $a[v \mapsto \mathrm{true}]$ and some $C_1 \in F$ is falsified by $a[v \mapsto \mathrm{false}]$. Neither can be free of $v$ (since \texttt{rest} is satisfied by $a$), and neither can contain the literal forced true, so $C_1 \in \texttt{posOnly}$ and $C_2 \in \texttt{negOnly}$. Their resolvent lies in $\mathrm{dpStep}(F, v)$, hence is satisfied by $a$, giving a literal satisfying either $C_1$ under $a[v \mapsto \mathrm{false}]$ or $C_2$ under $a[v \mapsto \mathrm{true}]$, a contradiction.
\end{proof}

\begin{theorem}[Soundness and Refutation Completeness of Resolution]
For every propositional CNF formula $F$,
\[
\mathrm{Unsatisfiable}(F) \iff F \vdash_{\mathrm{res}} \square \qquad (\texttt{resolution\_sound\_and\_complete}).
\]
\end{theorem}
\begin{proof}
Soundness is \texttt{resRefutation\_unsat}. Completeness (\texttt{resolution\_refutation\_complete}) inducts on the variable list $V$ covering $F$ (instantiated with $\mathrm{varsOfCNF}(F)$). When $V = []$, every clause must be empty; if $\square \notin F$, any assignment satisfies $F$, contradicting unsatisfiability, so $F \vdash_{\mathrm{res}} \square$ by \texttt{ax}. For $V = v :: V'$, \texttt{dpStep\_equisat} shows $\mathrm{dpStep}(F, v)$ is unsatisfiable and uses only variables in $V'$; the induction hypothesis gives $\mathrm{dpStep}(F, v) \vdash_{\mathrm{res}} \square$, which lifts to $F \vdash_{\mathrm{res}} \square$ via \texttt{resDerives\_lift} and \texttt{dpStep\_derivable}.
\end{proof}

\section{Conditioning, DPLL Simplification Rules, and Completeness}

Conditioning a clause $C$ on literal $l$ (\texttt{assignClause C l}) returns \texttt{none} if $l \in C$ and \texttt{some (removeLit C l.neg)} otherwise; conditioning a formula (\texttt{assignCNF F l}) maps this over $F$ via \texttt{filterMap}.

\begin{proposition}[Conditioning, Unit Step, and Splitting]
For every CNF formula $F$, assignment $a$, literal $l$, and variable $v$:
\begin{enumerate}
\item $\mathrm{satCNF}\,(a[l.\mathrm{var} \mapsto l.\mathrm{pos}])\,F \iff \mathrm{satCNF}\,a\,(\mathrm{assignCNF}\,F\,l)$ (\texttt{satCNF\_assign\_iff}).
\item $\mathrm{EquivCNF}([l] :: \mathrm{assignCNF}\,F\,l,\; [l] :: F)$ (\texttt{unit\_step\_equiv}), and if $[l] \in F$ then $\mathrm{Equisat}(\mathrm{assignCNF}\,F\,l,\; F)$ (\texttt{unit\_step\_equisat}).
\item If $[l] \in F$, $C \in F$, and $\bar{l} \in C$, then $F \vdash_{\mathrm{res}} \mathrm{removeLit}(C, \bar{l})$ (\texttt{unit\_res\_step}).
\item $\mathrm{Satisfiable}(F) \iff \mathrm{Satisfiable}(F|_{+v}) \lor \mathrm{Satisfiable}(F|_{-v})$ (\texttt{split\_sat\_iff}) and dually for unsatisfiability (\texttt{split\_unsat\_iff}).
\end{enumerate}
\end{proposition}

\subsection{Pure-Literal Elimination}

A literal $l$ is \emph{pure} in $F$ (\texttt{IsPure F l}) if $l$ occurs in $F$ and $\bar{l}$ does not. Define \texttt{pureElim F l} by filtering out all clauses containing $l$. We prove that on pure literals, \texttt{pureElim F l = assignCNF F l} (\texttt{pureElim\_eq\_assignCNF}), that pure-literal elimination preserves equisatisfiability (\texttt{pure\_elim\_equisat}), and that it strictly decreases the number of clauses (\texttt{pure\_elim\_length\_lt}). Moreover, we exhibit an explicit counterexample showing it does \emph{not} preserve logical equivalence in general (\texttt{pure\_elim\_not\_equiv}): for $F = [[+0]]$ and $l = +0$, the all-false assignment satisfies $\mathrm{pureElim}(F, l) = []$ but not $F$.

\subsection{Iterated Unit Propagation and Termination Measure}

Define the termination measure $\mathrm{varCount}(F) := |\mathrm{varsOfCNF}(F)|$, where $\mathrm{varsOfCNF}(F)$ is the deduplicated list of variables occurring in $F$. Conditioning on any literal occurring in $F$ strictly decreases $\mathrm{varCount}$ (\texttt{assignCNF\_varCount\_lt}). Using well-founded recursion on $\mathrm{varCount}(F)$, \texttt{unitProp F} repeatedly selects the first unit clause via \texttt{findUnit}, conditions on its literal, and records the propagated literals on a trail, returning $(G, \mathrm{trail})$.

\begin{theorem}[Iterated Unit Propagation]
For every CNF formula $F$, writing $(G, T) := \mathrm{unitProp}(F)$:
\begin{enumerate}
\item $G$ contains no unit clauses (\texttt{unitProp\_no\_unit}), and the explicit termination bound $\mathrm{varCount}(G) + |T| \le \mathrm{varCount}(F)$ holds (\texttt{unitProp\_step\_bound}).
\item Variables in $T$ are pairwise distinct (\texttt{unitProp\_trail\_nodup\_vars}) and disjoint from $\mathrm{varsOfCNF}(G)$ (\texttt{unitProp\_vars\_disjoint\_trail}).
\item For every assignment $a$, $\mathrm{satCNF}\,a\,F \iff (\forall l \in T,\; \mathrm{evalLit}\,a\,l = \mathrm{true}) \land \mathrm{satCNF}\,a\,G$ (\texttt{unitProp\_sat\_iff}).
\item $\mathrm{Equisat}(G, F)$ (\texttt{unitProp\_equisat}); if $\square \in G$, then $\mathrm{Unsatisfiable}(F)$ (\texttt{unitProp\_empty\_clause\_unsat}); if $G = []$, then \texttt{posTrailAssign T} satisfies $F$ (\texttt{unitProp\_trail\_assign\_sat}).
\end{enumerate}
\end{theorem}

Here $\mathrm{posTrailAssign}(T)(v) := \mathrm{decide}(\mathrm{mkPos}(v) \in T)$ assigns \texttt{true} precisely to positively propagated variables and \texttt{false} to all others.

\subsection{Complete Verified DPLL}

Combining \texttt{unitProp}, \texttt{findPure}/\texttt{pureElim}, empty-clause/empty-formula checks, and branching on the first remaining variable (\texttt{firstVar}), we define a total decision procedure \texttt{dpll : CNF -> Bool} terminating by $\mathrm{varCount}(F)$. By induction on \texttt{dpll.induct}, we prove both soundness and completeness:
\begin{align*}
\mathrm{dpll}(F) = \mathrm{true} &\iff \mathrm{Satisfiable}(F) && (\texttt{dpll\_complete\_iff}), \\
\mathrm{dpll}(F) = \mathrm{false} &\iff \mathrm{Unsatisfiable}(F) && (\texttt{dpll\_unsat\_iff}).
\end{align*}

\section{Horn-SAT Completeness and Minimal Model Construction}

Define $\mathrm{posCount}(C)$ as the number of positive literal occurrences in $C$. A clause is \emph{Horn} (\texttt{IsHornClause C}) if $\mathrm{posCount}(C) \le 1$, and a formula is Horn (\texttt{IsHornCNF F}) if every clause in it is Horn. We prove that the Horn class is closed under conditioning (\texttt{assignCNF\_isHorn}), binary resolution (\texttt{resolvent\_isHorn}, since the pivot and its complement cannot both be negative), and iterated unit propagation (\texttt{unitProp\_isHorn}).

\begin{lemma}[Unit-Free Horn Formulas]
Every Horn clause of length at least $2$ contains at least one negative literal (\texttt{horn\_clause\_has\_neg\_of\_len\_ge\_2}). Hence any Horn CNF formula containing neither the empty clause nor any unit clause is satisfied by the all-false assignment (\texttt{horn\_no\_unit\_all\_false\_sat}).
\end{lemma}

\begin{theorem}[Horn-SAT Completeness and Unique Minimal Model]
Let $F$ be a Horn CNF formula and write $(G, T) := \mathrm{unitProp}(F)$.
\begin{enumerate}
\item $\mathrm{Satisfiable}(F) \iff \square \notin G$ (\texttt{horn\_sat\_iff\_no\_empty\_after\_unitProp}), and $\mathrm{Unsatisfiable}(F) \iff \square \in G$ (\texttt{horn\_unsat\_iff\_empty\_after\_unitProp}).
\item Whenever $\square \notin G$, the explicit assignment $m := \mathrm{posTrailAssign}(T)$ satisfies $F$ (\texttt{horn\_minModel\_sat}).
\item For every model $a \models F$ and every variable $v$, $m(v) = \mathrm{true} \implies a(v) = \mathrm{true}$ (\texttt{horn\_minModel\_minimal}), and $m$ is the \emph{unique} pointwise minimum model of $F$ (\texttt{horn\_minModel\_unique}).
\item Models of $F$ are closed under pointwise conjunction: if $a \models F$ and $b \models F$, then $(v \mapsto a(v) \land b(v)) \models F$ (\texttt{horn\_models\_closed\_under\_and}).
\item For every variable $v$, $F \models [\mathrm{mkPos}(v)] \iff \mathrm{Unsatisfiable}(F) \lor \mathrm{mkPos}(v) \in T$ (\texttt{horn\_entails\_pos\_iff}).
\item The Boolean procedure $\mathrm{hornSat}(F) := \neg\,(\mathrm{unitProp}(F).1.\mathrm{contains}\,\square)$ decides Horn-SAT: $\mathrm{hornSat}(F) = \mathrm{true} \iff \mathrm{Satisfiable}(F)$ (\texttt{hornSat\_iff}), terminating in at most $\mathrm{varCount}(F)$ propagation steps (\texttt{unitProp\_step\_bound}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(2), $m$ satisfies every literal in $T$ by \texttt{evalLit\_posTrailAssign\_of\_mem} and \texttt{unitProp\_trail\_nodup\_vars}. Because $G$ is Horn, empty-clause-free, and unit-free, the all-false assignment satisfies $G$; since the variables of $G$ are disjoint from those of $T$, $m$ agrees with all-false on every literal occurring in $G$, so $m \models G$. By \texttt{unitProp\_sat\_iff}, $m \models F$. Parts~(1) and~(3) follow directly from \texttt{unitProp\_empty\_clause\_unsat} and \texttt{unitProp\_sat\_iff}: any variable with $m(v) = \mathrm{true}$ has $\mathrm{mkPos}(v) \in T$ and hence must be \texttt{true} in every model of $F$. Part~(4) uses that in any Horn clause, if both $a$ and $b$ rely on positive literals, the clause can contain only one positive literal, so they must agree on it. Part~(5) tests entailment on the minimal model $m$.
\end{proof}

Finally, \texttt{unitProp\_incomplete\_nonHorn} proves that the Horn hypothesis is essential: the unsatisfiable 2-SAT formula
\[
F_{\mathrm{ex}} = \bigl\{\{+0, +1\},\; \{+0, -1\},\; \{-0, +1\},\; \{-0, -1\}\bigr\}
\]
contains no unit clauses, so $\mathrm{unitProp}(F_{\mathrm{ex}}) = (F_{\mathrm{ex}}, [])$ leaves $\square \notin (\mathrm{unitProp}\,F_{\mathrm{ex}}).1$.

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{ResolutionHorn.lean} (1{,}847 lines, 70{,}761 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Across the 41 audited declarations recorded verbatim in \texttt{anc/verification.log}: 1 uses only \texttt{propext}, 17 use \texttt{propext, Quot.sound}, and 23 use \texttt{propext, Classical.choice, Quot.sound}. Table~\ref{tab:axioms} lists the complete audit.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Literal negation semantics & \texttt{evalLit\_neg} & \texttt{propext} \\
Tautology soundness & \texttt{isTaut\_valid} & \texttt{propext, Quot.sound} \\
Tautology iff validity & \texttt{isTaut\_iff\_valid} & \texttt{propext, Quot.sound} \\
Tautology elimination equiv. & \texttt{elimTaut\_equiv} & \texttt{propext, Quot.sound} \\
Subsumption elimination equiv. & \texttt{elimSubsumed\_equiv} & \texttt{propext, Quot.sound} \\
Pairwise non-subsumption & \texttt{elimSubsumed\_pairwise\_nonSubsuming} & \texttt{propext, Quot.sound} \\
Resolution rule soundness & \texttt{resolution\_sound} & \texttt{propext, Quot.sound} \\
Resolution derivation soundness & \texttt{resDerives\_sound} & \texttt{propext, Quot.sound} \\
Refutation implies unsat & \texttt{resRefutation\_unsat} & \texttt{propext, Quot.sound} \\
DP elimination equisat & \texttt{dpStep\_equisat} & \texttt{propext, Classical.choice, Quot.sound} \\
Resolution refutation completeness & \texttt{resolution\_refutation\_complete} & \texttt{propext, Classical.choice, Quot.sound} \\
Resolution sound and complete & \texttt{resolution\_sound\_and\_complete} & \texttt{propext, Classical.choice, Quot.sound} \\
Conditioning characterization & \texttt{satCNF\_assign\_iff} & \texttt{propext, Quot.sound} \\
Unit step equivalence & \texttt{unit\_step\_equiv} & \texttt{propext, Quot.sound} \\
Unit step equisat & \texttt{unit\_step\_equisat} & \texttt{propext, Quot.sound} \\
Unit resolution step & \texttt{unit\_res\_step} & \texttt{propext, Quot.sound} \\
Splitting lemma (sat) & \texttt{split\_sat\_iff} & \texttt{propext, Quot.sound} \\
Splitting lemma (unsat) & \texttt{split\_unsat\_iff} & \texttt{propext, Quot.sound} \\
Pure elim equals conditioning & \texttt{pureElim\_eq\_assignCNF} & \texttt{propext, Quot.sound} \\
Pure-literal elimination equisat & \texttt{pure\_elim\_equisat} & \texttt{propext, Quot.sound} \\
Pure elim not logically equiv. & \texttt{pure\_elim\_not\_equiv} & \texttt{propext, Quot.sound} \\
Unit propagation semantics & \texttt{unitProp\_sat\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit propagation equisat & \texttt{unitProp\_equisat} & \texttt{propext, Classical.choice, Quot.sound} \\
Empty clause implies unsat & \texttt{unitProp\_empty\_clause\_unsat} & \texttt{propext, Classical.choice, Quot.sound} \\
Trail assignment satisfies $F$ & \texttt{unitProp\_trail\_assign\_sat} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit propagation step bound & \texttt{unitProp\_step\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
DPLL completeness (sat) & \texttt{dpll\_complete\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
DPLL completeness (unsat) & \texttt{dpll\_unsat\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Conditioning preserves Horn & \texttt{assignCNF\_isHorn} & \texttt{propext, Classical.choice, Quot.sound} \\
Resolution preserves Horn & \texttt{resolvent\_isHorn} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit prop preserves Horn & \texttt{unitProp\_isHorn} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit-free Horn all-false sat & \texttt{horn\_no\_unit\_all\_false\_sat} & \texttt{propext, Classical.choice, Quot.sound} \\
Horn-SAT completeness iff & \texttt{horn\_sat\_iff\_no\_empty\_after\_unitProp} & \texttt{propext, Classical.choice, Quot.sound} \\
Horn-UNSAT iff empty clause & \texttt{horn\_unsat\_iff\_empty\_after\_unitProp} & \texttt{propext, Classical.choice, Quot.sound} \\
Minimal model satisfies $F$ & \texttt{horn\_minModel\_sat} & \texttt{propext, Classical.choice, Quot.sound} \\
Pointwise minimality & \texttt{horn\_minModel\_minimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Minimal model uniqueness & \texttt{horn\_minModel\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Horn model intersection closure & \texttt{horn\_models\_closed\_under\_and} & \texttt{propext, Classical.choice, Quot.sound} \\
Entailed positive literal iff & \texttt{horn\_entails\_pos\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Horn-SAT decision procedure & \texttt{hornSat\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-Horn counterexample & \texttt{unitProp\_incomplete\_nonHorn} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{ResolutionHorn.lean} (namespace \texttt{ResolutionHorn}; 41 declarations, verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}